\documentclass[11pt,a4paper]{article}
\usepackage[margin=27.5mm,top=26mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{15,57,83}
\definecolor{link}{RGB}{0,88,120}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link]{hyperref}
\hypersetup{pdftitle={Logarithmic fluctuations of integer Lipschitz heights at the golden weight},
 pdfauthor={Pavel Voronin}, pdfsubject={The square lattice.}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\cA}{\mathcal A}
\newcommand{\ind}{\mathbf{1}}

\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\newcommand{\sect}[1]{\section{\texorpdfstring{\color{ink}#1}{#1}}}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{\color{ink}#1}\enspace}
\newcommand{\qa}{q_{\mathrm{abs}}}
\newcommand{\bH}{\overline h}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\logp}{\log^+}
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{plain}
\vspace*{-31pt}
\begin{center}
{\LARGE\bfseries\color{ink} Logarithmic fluctuations of integer\\[3pt]
Lipschitz heights at the golden weight\par}
\vspace{7pt}
{\large Pavel Voronin\par}
\vspace{3pt}
{\small\itshape 27 December 2026\par}
\end{center}
\vspace{-4pt}
\begin{abstract}
We study the restricted solid-on-solid model on the square lattice.
Each edge with a nonzero height increment has weight $t$. For $0<t\le1/\sqrt2$, we derive a logarithmic
upper bound on the height variance from a uniform lower bound on the
probability of a circuit of height at least two in a square annulus.
We also bound the exponential moment for arbitrary finite domains with
bounded boundary data. At the self-dual weight $t_*=(\sqrt5-1)/2$,
Hostetler's circuit theorem supplies the hypothesis. For a rectangle
with a connected set of fixed zeros containing its boundary, we obtain
two-sided covariance bounds. At each doubling from radius $r\ge\max\{r_0,s+2\}$,
the covariance increment has a uniform positive lower bound. Here $r_0$
is the circuit threshold and $s$ is the maximum-norm distance between sites.
We also estimate the variance of spatial averages.
\end{abstract}
\vspace{-5pt}

\sect{The model and the bounds}

We consider the restricted solid-on-solid model at the self-dual
weight $t_*=(\sqrt5-1)/2$ identified by den Nijs \cite{denNijs}.
Hostetler \cite[Theorem 1.1(ii)]{H} proved that the height variance
grows at least logarithmically with the distance to a boundary of
bounded height. We derive the corresponding upper bound from
\cite[Theorem 1.1(i)]{H}. This addresses question~1 in
\cite[Section 11]{H}.
The argument also gives the dependence of the two-point function on
the separation of the sites and on the distance to the fixed set.

\step{Model.}
Let $D\subset\Z^2$ be finite, with all nearest-neighbour edges between
its vertices. Its boundary $\partial D$ consists of vertices in $D$ with
a neighbour outside $D$. Fix integer data $\xi$ on a set $P\subseteq D$
that meets every component. An admissible field $h:D\to\Z$ agrees
with $\xi$ on $P$ and satisfies $|h_u-h_v|\le1$ on each edge $uv$.
Assume that the set of admissible fields is nonempty. On this set let
\[
 \Prob_D^\xi(h)=\frac{t^{N(h)}}{Z_D^\xi},\qquad
 N(h)=\#\{uv\in E(D):h_u\ne h_v\}.
\]
Write $\E_D^\xi$ and $\Var_D^\xi$ for expectation and variance.
We take $P=\partial D$ unless we specify another set.
Write $B_r(z)=\{u\in\Z^2:\norm{u-z}\le r\}$ and $B_r=B_r(0)$.
Centres are lattice vertices. Radii, scale indices and exploration levels
are integers. Paths use nearest-neighbour edges. A circuit is a simple
closed lattice path. It surrounds a set if the set lies in its interior.
Logarithms without a base are natural.

\step{Circuit hypothesis (C).}
There are $r_0\in\Z$, $r_0\ge8$, and $0<q<1$ such that for every
integer $r\ge r_0$,
\begin{equation}\label{eq:circuit}
 \Prob_{B_{2r}}^0\big(
 \text{a circuit in } B_{2r-1}\setminus B_{r-1}
 \text{ surrounds } B_{r-1}\text{ and has }h\ge2\big)\ge q .
\end{equation}
Only squares with zero boundary data occur in this hypothesis.
Throughout, $0<t\le1/\sqrt2$. Constants may depend on $t,q,r_0$.

\begin{theorem}[One point]\label{th:one}
Assume \textup{(C)}. Fix $|\xi|\le\ell$ on all of $\partial D$.
For $x\in D$, let $d=\dist_1(x,\partial D)$ be the lattice graph
distance. There are constants $C,C',\lambda_0>0$ such that
\begin{align}
 \Var_D^\xi(h_x)&\le \E_D^\xi h_x^2\le \ell^2+C\log(1+d),\label{eq:var}\\
 \E_D^\xi\cosh(\lambda h_x)&\le
 \cosh(\lambda\ell)\exp\!\big(C'\lambda^2\log(1+d)\big)
 \quad (|\lambda|\le\lambda_0).\label{eq:mgf}
\end{align}
\end{theorem}

\newpage
\begin{corollary}[Golden weight]\label{cor:gold}
At $t=t_*$, the bounds of Theorem~\ref{th:one} hold. For each fixed $\ell$,
the variance has order $\log d$ as $d\to\infty$, uniformly over
admissible boundary data with $|\xi|\le\ell$.
\end{corollary}
\begin{proof}
We use \cite[Theorem 1.1(i) and Definition 7.1]{H} as stated.
There $\Lambda_n=B_{n-1}$. Take $n=r$, $D=B_{2r}$, $k=2$ and zero data
on $\partial D$, with boundary bound $1$. Thus \eqref{eq:circuit}
holds with $q=\min\{c(2,1),1/2\}$ and
$r_0=\max\{8,\lceil n_1(2,1)\rceil\}$. We have $t_*<1/\sqrt2$.
The lower bound is due to Hostetler \cite[Theorem 1.1(ii)]{H}.
We also derive it from \textup{(C)} in Section~\ref{sec:pair}.
\end{proof}

For $d\ge2$, $\log(1+d)\le2\log d$. The correction at small distances
is necessary. In $B_1$ with zero boundary data the centre has $d=1$
and variance $2t^4/(1+2t^4)>0$.

\step{Two points.}
Let $V$ be a lattice rectangle with at least two rows and two columns.
Let $K\subseteq V$ be nonempty and connected. Write $\Prob_K$ for the
law on $V$ with height zero on $K$ and no other restrictions on the
boundary. Let $\E_K$ denote expectation under $\Prob_K$ and put
$G_K(x,y)=\E_K[h_xh_y]$. By sign symmetry this is the covariance.
In a square $B$ with zero boundary data we write $G_B^0$.

\begin{theorem}[Two points]\label{th:two}
Assume \textup{(C)} and $\partial V\subseteq K$. For $x,y\in V\setminus K$
set
\[
 R=\dist_\infty(x,K),\quad s=\norm{x-y},\quad
 a=\max\{r_0,s+2\},\quad \qa=2q-q^2.
\]
For every integer $r\ge a$ with $2r\le R$,
\begin{equation}\label{eq:step}
 G_K(x,y)\ \ge\ G^0_{B_r(x)}(x,y)+4\qa .
\end{equation}
With $\logp u=\max\{0,\log u\}$, we have
\begin{equation}\label{eq:pair}
 4\qa\max\{0,\floor{\log_2(R/a)}\}\ \le\ G_K(x,y)\
 \le C\left(1+\logp\frac{R}{1+s}\right).
\end{equation}
\end{theorem}

Thus the covariance has order $\log(R/(1+s))$ when $R/(1+s)$ tends to
infinity. For $v_r=\Var_{B_r}^0(h_0)$, equation~\eqref{eq:step} gives
$v_{2r}\ge v_r+4\qa$ for every $r\ge r_0$.
These bounds do not determine a leading coefficient.
The factor $\qa$ applies to circuits of $|h|$. We keep the original
one-sided probability $q$ in \textup{(C)}.

\step{Relation to earlier work.}
Duminil-Copin, Karrila, Manolescu and Oulamara
\cite[Section 5.2, Lemmas 5.3, 5.4 and 5.6]{DKMO} grow a set of known
heights and then approach the point of interest in the six-vertex model.
Karrila \cite[Section 10.4, Proposition 10.2 and Lemmas 10.3, 10.5]{K}
uses a related argument for Lipschitz heights. The lattice hypotheses
of \cite[Theorem 6.3(ii)]{K} include a degree bound of three.
Hostetler \cite[Lemmas 7.9--7.11]{H} explores a square from its boundary
at a fixed level. He translates the field inside the remaining region
around the origin and keeps both terms in a one-point recursion.

We start from an arbitrary connected set of fixed zeros, including
a single vertex in a sufficiently large rectangle with free boundary.
Successive comparisons for $|2-h|$ and $|h|$ give a low walk meeting
the fixed set. We stop at a random level when the explored set hits a
target or separates two sites. The level has a geometric tail, and the
conditional law admits a translation on each remaining component.
Theorem~\ref{th:one} allows disconnected boundaries.

For comparison, \cite[Section 3]{OAI} gives a logarithmic covariance
upper bound for bulk points with zero boundary data on the triangular
lattice at $1/\sqrt2\le t\le1$. Theorem~\ref{th:two} concerns the square
lattice. Its lower bound uses the sign symmetry of nonzero components
and two different conditional expectations at a fixed level.
Corollary~\ref{cor:block} gives the resulting bounds for the height
averaged over a square.

\newpage
\sect{Comparison and a walk through the fixed set}

\begin{lemma}[Comparison of absolute values]\label{lem:order}
Let the fixed set $P$ meet each component of a finite graph.
For nonnegative data $\xi$ on $P$, the law of $|h|$ is positively
associated. It increases stochastically with the data on this same set.
With $\xi\ge0$ held fixed, the conditional law of $|h|$ increases
with feasible observations of $|h|$ on any one additional set.
In particular, fixing additional zeros decreases the law whenever
feasible. For arbitrary signed data $\xi$, the law of $|h|$ is
dominated by the law for data $|\xi|$.
\end{lemma}
\begin{proof}
We give the argument of \cite[Lemmas 3.10, 3.12 and Proposition 3.11]{H}
in the form we need. Put $m=|h|$ and $S=\{m>0\}$. The sign is constant on each component of $S$.
For nonnegative data on $P$, the weight at the prescribed values is
\[
 W_P(m)=2^{k_P(S)}
 \prod_{uv\in E}t^{|m_u-m_v|}\ind_{\{|m_u-m_v|\le1\}},
\]
where $k_P(S)$ counts components of $S$ disjoint from $P$. We treat
the values on $P$ as variables until we condition on them.

For another admissible modulus $n$ with support $T$, let $b$ count
edges from $S\setminus T$ to $T\setminus S$. Then
\[
 k_P(S\cup T)+k_P(S\cap T)-k_P(S)-k_P(T)\ge -b .
\]
To see this, add a vertex joined to all of $P$ and include it in both
supports. The number of components minus one now equals $k_P$.
The rank of the oriented incidence matrix on an edge set is submodular, by
the dimension formula for two column spans. The induced edge set on
the union has $b$ extra edges beyond the union of the two edge sets.
The intersection has no extra edges. Subtract the ranks from the
respective vertex counts to get the inequality.

Both $m\wedge n$ and $m\vee n$ are Lipschitz. On the $b$ edges the
pairs $(1,0),(0,1)$ become $(0,0),(1,1)$. Each such edge gives a
factor $t^{-2}\ge2$. On other edges the sum of the two absolute
differences cannot increase when we sort the two values at each end.
Thus $W_P(m\wedge n)W_P(m\vee n)\ge W_P(m)W_P(n)$.

The FKG inequality \cite{FKG} gives positive association. To compare
two ordered assignments on $P$, restrict $W_P$ to their union of
fibres. This set is closed under minimum and maximum. The indicator of
the larger assignment is increasing on this set, so FKG gives the
comparison. Each fibre is finite since $P$ meets every component.

Now keep $\xi\ge0$ fixed on $P$. Compare two feasible observations
$|h|_A=a$ and $|h|_A=b$, with $a\le b$, by the same argument on
the two fibres of $W_P$. We keep the original set $P$ in the weight.
Observing a modulus leaves the sign free on a positive component
disjoint from $P$. Conditioning on additional zeros is conditioning on
a decreasing event.

For signed data, start with $|\xi|$ and forbid paths in $S$ between
fixed sites with opposite prescribed signs. This event is decreasing.
On it the number of free signs is unchanged. Conditioning therefore
gives exactly the desired modulus law.
\end{proof}

For the rest of the paper assume \textup{(C)}. In the rectangle $V$
with zeros on the connected set $K$, call $(z,r)$ admissible if
\begin{equation}\label{eq:geom}
 z\in V,\quad r\in\Z_{\ge r_0},\quad B_{2r}(z)\subseteq V,\quad
 K\cap B_{r-2}(z)\ne\varnothing,\quad K\setminus B_{2r}(z)\ne\varnothing.
\end{equation}
Write $\cA(z,r)$ for the family of closed lattice walks with nonzero
winding number about $z$ whose vertices $u$ satisfy
$r-1\le\norm{u-z}\le2r$. Every such walk meets $K$. A path in $K$ from
$B_{r-2}(z)$ to the exterior of $B_{2r}(z)$ must cross the walk at
a lattice vertex.

\newpage
\begin{lemma}[A low walk]\label{lem:walk}
For each admissible $(z,r)$, with $\Prob_K$-probability at least $q$,
some walk in $\cA(z,r)$ has $h\le1$ throughout.
\end{lemma}
\begin{proof}
\emph{First comparison.}
Set $B=B_{2r}(z)$. Apply the boundary argument of
\cite[Proposition 3.13]{H} to $f=2-h$. This field has the same edge
weights and equals $2$ on $K$.
Existence of the required walk is equivalent to existence of a walk
in $\cA(z,r)$ with $|f|\ge1$. In fact the sign is constant along the
latter walk and is positive at its intersection with $K$.

The last event increases with $|f|$. Condition $|f|$ on $\partial B$
to equal the simultaneous minimum
\[
 m(u)=\max\{0,2-\dist_V(u,K)\},
\]
where $\dist_V$ is graph distance in $V$. The same formula extends
to $V$ and all positive minima have forced positive sign. This
conditioning can only decrease the probability by
Lemma~\ref{lem:order}. It fixes $h=2-m\in[0,2]$ on $\partial B$.
The conditional law in $B$ now has these data and height zero on
$K\cap B$, by factorisation of the edge weights.

\emph{Second comparison.}
In the conditional law, consider the event that a path of nonzero
$h$ in $B$ joins $\partial B$ to $B_{r-1}(z)$. This event increases
with $|h|$. By
Lemma~\ref{lem:order} its probability can only increase if we first
remove all interior zero constraints and then raise the boundary
values to $2$. With this constant boundary, any such path is positive.
By (C) applied to $2-h$, a circuit with $h\le0$ blocks it with
probability at least $q$. Thus, in the conditioned law, the probability
of no such path is at least $q$.

\emph{Construction of the walk.}
Suppose there is no such path. Delete the
vertices reachable from $\partial B$ in $\{h\ne0\}$, including all
nonzero boundary vertices. Let $U$ be the remaining component
containing $B_{r-1}(z)$. Every vertex of $U$ next to its complement in $\Z^2$ has height zero.
If it were nonzero, it would be a starting vertex on $\partial B$
or have a reachable neighbour.

Take the unit squares centred at vertices of $U$. Orient their boundaries
counterclockwise and cancel common sides. The remaining sides decompose
into closed walks with total winding number one about $z$. On a walk
of nonzero winding, replace each side by the centre of its incident
square in $U$. These centres have height zero and radius at least $r-1$,
since all neighbours of $B_{r-2}(z)$ belong to $U$. Successive centres
coincide or are neighbours along an edge or a diagonal. In the diagonal
case insert a common neighbour that keeps a coordinate of maximal
absolute displacement of the first centre. It lies in $B$, has radius
at least $r-1$ and has height at most one. Suppress only consecutive repetitions in
cyclic order. Each change deforms the curve within the squares incident
to a corner of the original walk. These squares avoid $z$ since $r\ge8$.
The winding number is unchanged. This gives the required walk in the
conditioned law, and the first comparison transfers the bound to $\Prob_K$.
\end{proof}

\sect{Stopping at a constant boundary level}

We adapt the fixed-level exploration of \cite[Lemmas 7.9 and 7.10]{H}.
The initial set $K$ need not contain the boundary. We use the same
search order at each level and examine every neighbour of each
reached vertex.

For an integer $j\ge1$ let $S_j$ be the component containing $K$ in
$\{|h|\le j\}$. Let $F_j$ be the union of $S_j$ and all its neighbours in $V$.
We use two increasing conditions on a connected set $S$ containing $K$.
\begin{enumerate}
 \setlength\itemsep{1pt}
 \item For a given nonempty connected set $A\subseteq V$, the set $S$ meets $A$.
 \item For given $x,y\in V$, the set $S$ contains $x$ or $y$, or the two
       vertices lie in different components of $V\setminus S$.
\end{enumerate}
For either condition, define $J$ as the first $j\ge1$ for which
$S_j$ satisfies it. This level is finite since eventually $S_j=V$.
Set $F=F_J$. We say an admissible pair
\emph{suffices} if $K$ together with any walk in $\cA(z,r)$ satisfies
the chosen condition.

\newpage
\begin{lemma}[Constant boundary level]\label{lem:cut}
For any component $U$ of $V\setminus S_j$, the vertices in
$U$ adjacent to $S_j$ all have a common height
$b_U\in\{-(j+1),j+1\}$.
\end{lemma}
\begin{proof}
Those vertices have absolute value $j+1$ by reachability and the
increment constraint. Both $U$ and $V\setminus U$ are connected,
since every other component of $V\setminus S_j$ touches $S_j$.
Thus the cut between $U$ and $V\setminus U$ is minimal.
This is the rectangle case of Tim\'ar's boundary connectivity lemma
\cite[Lemma 2]{Timar}. We include the argument.

Let $E$ be the cut of $U$. Put two edges of $E$ in the same class
if they can be joined by a sequence of edges of $E$ in which consecutive
edges belong to a common unit square. Each unit square meets $E$ in an
even number of edges. These edges all lie in one class if present.
Thus each class meets the boundary of every unit square evenly.
The boundaries of the unit squares generate the cycle space over
$\mathbb F_2$. Indeed, a simple cycle is the sum modulo two of the
squares inside it, since interior edges cancel. Each class therefore
meets every cycle evenly.
For a given class, label each vertex by the parity of the number of
class edges on a path to it from a fixed vertex. This label is independent
of the path. The labels differ precisely across the class edges, so the
class is itself a cut. Minimality implies there is only one class.

On a common unit square the two endpoints in $U$ of the cut edges
are at graph distance at most two. Opposite heights of absolute value
$j+1$ differ by at least four. The sign is therefore constant.
\end{proof}

At $j=0$ the lemma fails. On a square with cyclic heights $0,1,0,-1$,
fix only the first vertex. The other three form one component, but
its two vertices next to the fixed vertex have opposite signs.

\begin{lemma}[Tail of the first level]\label{lem:tail}
If an admissible pair suffices, then
\begin{equation}\label{eq:tail}
 \Prob_K(J>2k-1)\le 2(1-q)^k,\qquad k\in\Z_{\ge1}.
\end{equation}
\end{lemma}
\begin{proof}
First use the one-sided component containing $K$ in $\{h\le j\}$,
with the same success condition.
At $j=1$, Lemma~\ref{lem:walk} gives success with probability at
least $q$. After failure at level $j$, reveal the entire component
and its neighbours. Each neighbour outside the component has height
$j+1$. Let $P_j$ consist of that component and its neighbours.
Translate the heights off $P_j$ by $-(j+1)$ and set the heights on
$P_j$ to zero. Conditional on the revealed values, the new law is
$\Prob_{P_j}$. Indeed, every edge from $P_j$ to the unobserved set
has its fixed endpoint at height $j+1$ before translation. All edges
inside $P_j$ contribute a constant to the conditional weight.
A search in a fixed order reads no height outside $P_j$, so its
outcome imposes no other constraint.

The enlarged set is connected and reachable at level $j+1$ in the
original field. It contains all previously tested vertices.
The pair remains admissible because the fixed set only grows.
It still suffices by monotonicity. A walk at level at most $1$ in the
translated field now gives success at level $j+2$ in the original
field. Hence Lemma~\ref{lem:walk} bounds the conditional failure
probability by $1-q$. Iteration gives at most $(1-q)^k$ for failure
at $2k-1$. The same holds for $-h$.

If the two-sided exploration fails at $j$, a component $U$ of
$V\setminus S_j$ contains all of $A$ in the first case, or both
$x,y$ in the second. By Lemma~\ref{lem:cut}, one of the two
one-sided explorations cannot enter $U$. Indeed, its first point
of entry would have the forbidden sign and absolute value $j+1$.
For the first stopping rule the one-sided component from $K$ misses
$A$. For the
second rule, $x$ and $y$ remain connected inside $U$. Thus failure
of the two-sided search forces failure of at least one of the two
one-sided searches at the same level. A union bound gives \eqref{eq:tail}.
\end{proof}

\newpage
\begin{lemma}[Conditional translation]\label{lem:shift}
Explore $S_j$ and its neighbours in order of increasing $j$, up to
and including $J$. Complete the last exploration even after success.
Let $\mathcal T$ record the revealed vertices and their heights.
Define $\beta_v=h_v$ on $S_J$ and $\beta_v=b_U$ on each component
$U$ of $V\setminus S_J$. Then
\begin{equation}\label{eq:translate}
 \mathcal L(h-\beta\mid\mathcal T)=\Prob_F,\qquad
 |\beta_v|\le J+1 .
\end{equation}
The same identity holds for the record at a fixed level $j\ge1$ with
$J$ replaced by $j$ and $F$ by $F_j$.
\end{lemma}
\begin{proof}
We have $F_j\subseteq S_{j+1}$, so all earlier tests involve vertices
in $F$. On every extension of the observed values the search reads the
same heights in the same order. Hence it reaches the same stopping level
and completes the same final set. Lemma~\ref{lem:cut} makes
$\beta$ measurable with respect to this record and equal to $h$ on $F$.
Every edge with an endpoint outside $F$ lies within a single component
of $V\setminus S_J$. Subtracting $\beta$ preserves its increment.
On edges inside $F$ the old weight is fixed and the new weight is one.
The inverse translation maps every field with zeros on $F$ to an
extension. This weight-preserving correspondence up to a constant
proves \eqref{eq:translate}.
\end{proof}

For a fixed $x$ put $M_K(\lambda)=\E_K\cosh(\lambda h_x)$.
By sign symmetry of the translated field,
\begin{align}
 \E_K[\cosh(\lambda h_x)\mid\mathcal T]
   &=\cosh(\lambda\beta_x)M_F(\lambda),\label{eq:cost1}\\
 \E_K[h_xh_y\mid\mathcal T]
   &=\beta_x\beta_y+G_F(x,y).\label{eq:cost2}
\end{align}
These identities also hold if a point lies in $F$. When an admissible
pair suffices, \eqref{eq:tail} gives constants $C_0,\lambda_0>0$ with
\begin{equation}\label{eq:cost}
 M_K(\lambda)\le e^{C_0\lambda^2}\sup_F M_F(\lambda)
 \quad (|\lambda|\le\lambda_0),\qquad
 G_K(x,y)\le C_0+\sup_F G_F(x,y).
\end{equation}
The suprema are over all possible final sets. For
$0<\lambda_0<-\frac12\log(1-q)$, the tail bound \eqref{eq:tail}
bounds $\E_K[(J+1)^2e^{\lambda_0(J+1)}]$ uniformly. Use
$\cosh u-1\le u^2e^{|u|}/2$ and $|\beta_x\beta_y|\le(J+1)^2$.
The bounds in \eqref{eq:cost} also hold, with adjusted constants,
if $J$ is deterministically bounded. In particular a path of length
$L$ from $K$ to $A$ gives $J\le\max\{1,L\}$.

\sect{From one fixed vertex to an arbitrary boundary}

We use the growth and approach steps of \cite[Section 5.2]{DKMO} in a
rectangle with a free boundary. Set
$m_0=16(r_0+1)$. All squares mentioned below must fit in $V$.
For each integer $m\ge m_0$ take $r=\lfloor m/4\rfloor$ and
$p=\lfloor m/8\rfloor$. Then $p\ge m/16$ and $r-2\ge p$.

\step{Growing from a vertex.}
Suppose $w\in K$ and $K$ reaches distance $m$ from $w$ in the
maximum norm. Choose $z\in K$ at distance exactly $m$ by connectivity.
Since $w$ is outside $B_{2r}(z)$, \eqref{eq:geom} holds.
Choose a signed coordinate vector $e$ with
$\norm{z+ue-w}=m+u$ for $u\ge0$. Use the connected target
\[
 A=\{z+ie:r-1\le i\le 2r,\ i\in\Z\}.
\]
Every walk in $\cA(z,r)$ crosses the ray from $z$ in direction $e$.
The ray and the walk meet at a lattice vertex of $A$ even if they
share an edge. Thus the pair suffices and the final set
reaches distance at least $m+p$ from $w$.

\step{Approaching a point.}
Now suppose $m=\dist_\infty(x,K)\ge m_0$ and $\diam_\infty K>4r$.
Take a nearest $z\in K$. The diameter condition gives
\eqref{eq:geom}. Use $A=B_{m-p}(x)$. The segment from $z$ to $x$
crosses each walk in $\cA(z,r)$ since $x$ lies outside $B_{2r}(z)$.
Every point of a walk edge has radius at least $r-1$ about $z$.
Indeed, the minimum radius on a unit lattice edge occurs at an endpoint.
At the crossing, the remaining distance along the segment in maximum
norm is at most $m-r+1$. A vertex of the crossed edge is therefore
within $m-r+2\le m-p$ of $x$. This proves that the pair suffices.
The new distance is at most $m-p$.

\newpage
\begin{proof}[Proof of Theorem~\ref{th:one}]
First fix only $h_w=0$ in a free rectangle containing
$B_{16(D_0+m_0)}(w)$, where $D_0=\norm{x-w}\ge1$.
We claim that for $|\lambda|\le\lambda_0$,
\begin{equation}\label{eq:onepin}
 M_{\{w\}}(\lambda)
 \le \exp\!\big(C'\lambda^2\log(1+D_0)\big).
\end{equation}
For $D_0\le m_0$ use $|h_x|\le 2m_0$ and
$\cosh u\le e^{u^2/2}$. Otherwise take a single target vertex
$m_0$ horizontal steps from $w$. The last observation of Section~3
bounds the cost of reaching it. Starting with $m=m_0$, repeat the
growth step with $m$ replaced by $m+\lfloor m/8\rfloor$ until
$m\ge4D_0$. The guaranteed radius increases by a factor of at least
$17/16$, even if the actual set reaches farther. Thus the number of
steps is $O(\log(1+D_0))$. During growth, $m<4D_0$ at the start of
each step, so $B_{2r}(z)\subseteq B_{6D_0}(w)$.

Now the diameter is at least $4D_0$, and the distance to $x$ is at
most $D_0$. Repeat the approach step until the distance is below
$m_0$. Each step leaves at most $15/16$ of the previous distance.
Here $\norm{z-w}\le 2D_0$ and $2r\le D_0/2$.
The required squares again lie in the rectangle. At the end
$|h_x|\le2m_0$ under the new zero data. The step count is uniform
over all possible sets in the suprema in \eqref{eq:cost}.
Multiplication of the bounds gives \eqref{eq:onepin}.

Suppose $d\ge1$ and take a closest $w\in\partial D$ in lattice
graph distance. Embed $D$ in a rectangle as above. Starting with
the single zero at $w$, pin all of $\partial D$ and $V\setminus D$
to zero. This gives the zero-boundary law on $D$ and decreases
$|h|$ stochastically by Lemma~\ref{lem:order}. Also $D_0\le d$.
For general data, Lemma~\ref{lem:order} compares $|h|$ first with
the law for $|\xi|$ and then with that for the constant $b=\floor\ell$.
Translation by $b$ and sign symmetry give
\[
 \E_D^\xi\cosh(\lambda h_x)
 \le \E_D^b\cosh(\lambda h_x)
 =\cosh(\lambda b)\E_D^0\cosh(\lambda h_x).
\]
This proves \eqref{eq:mgf}. Both sides agree at zero. Comparing the
second derivatives there gives \eqref{eq:var} with $C=2C'$.
For $d=0$ both estimates follow from the fixed value.
\end{proof}

For $d\ge1$, $u\ge0$ and $c_1=\min\{1/(4C'),\lambda_0/2\}$, we obtain
\begin{equation}\label{eq:deviation}
 \Prob_D^\xi(|h_x|\ge\ell+u)
 \le 2\exp\left(-c_1\min\left\{\frac{u^2}{\log(1+d)},u\right\}\right).
\end{equation}
Indeed, use Markov's inequality for $\cosh(\lambda h_x)$ with
$\lambda=\min\{\lambda_0,u/(2C'\log(1+d))\}$ and the ratio bound
$\cosh(\lambda\ell)/\cosh(\lambda(\ell+u))\le 2e^{-\lambda u}$.

\sect{The covariance bounds}\label{sec:pair}

\begin{proof}[Proof of Theorem~\ref{th:two}, upper bound]
Enlarge $V$ and put all new vertices in $K$. The old boundary is
fixed to zero, so the law on $V$ and the distance $R$ are unchanged.
We can thus fit all the required squares in the enlarged rectangle
and keep the diameter of the fixed set above $4r$ at each step.
Use the approach step of Section~4 and the second inequality in
\eqref{eq:cost}.

If $s<16m_0$, approach $x$ to distance below $m_0$ and then reach
$x$ by a path of length at most $2m_0$. Once either point is fixed
the residual covariance is zero.
The number of steps is at most a constant times
$1+\log^+(R/(1+s))$, since $s$ is bounded in terms of $m_0$.

If $s\ge16m_0$, stop approaching when
$\dist_\infty(x,K)\le\lfloor s/8\rfloor$, with $K$ now denoting
the current fixed set. At each step the distance decreases by a factor of at least $16/15$,
so the total cost is at most $C(1+\logp(R/(1+s)))$.
Take $z=x$ and $r=\lfloor s/4\rfloor$.
Since $\floor{s/8}\le r-2$, \eqref{eq:geom} holds. A walk in $\cA(x,r)$ surrounds $x$ and
leaves $y$ outside, so this pair suffices for the separation condition.
After that last step $G_F(x,y)=0$. Either a point is fixed, or
the two fields lie in distinct components with fixed zero boundary
and are independent. This proves the upper bound.
\end{proof}

\newpage
\begin{proof}[Proof of Theorem~\ref{th:two}, lower bound]
We adapt the two terms in \cite[eq.~(7.3)]{H} to a product of heights.
The main point is to retain the same inner covariance in both terms.
Write $B_j=B_j(x)$ in this proof. Take $r\ge a$ with $2r\le R$.
Then $B_{2r}\subseteq V$ and $K\cap B_{2r-1}=\varnothing$, including
when $2r=R$. Put $I=B_{r-1}$ and $W=V\setminus I$. Both $x$ and $y$
belong to $I$.

\step{Conditioning on exterior moduli.}
For $m=|h|$ and $U\supseteq\{x,y\}$, define
\[
 \Phi_U(m)=m_xm_y\,
 \ind_{\{x\text{ and }y\text{ are connected in }U\cap\{m>0\}\}}.
\]
This function increases with $m$. Given all moduli, the signs on
the components of $\{m>0\}$ are independent and uniform under zero
data. Thus
\begin{equation}\label{eq:sign}
 \E_K[h_xh_y\mid m]=\Phi_V(m)\ge\Phi_I(m)\ge0 .
\end{equation}
For any feasible observation $m|_W=b$, Lemma~\ref{lem:order} gives
\begin{equation}\label{eq:exterior}
 \begin{aligned}
 \E_K[h_xh_y\mid m|_W=b]
 &\ge \E_K[\Phi_I(m)\mid m|_W=b]\\
 &\ge \E_K[\Phi_I(m)\mid m|_W=0]
 =G^0_{B_r}(x,y).
 \end{aligned}
\end{equation}
The zero observation fixes $\partial B_r$ and leaves exactly $I$
free. Nonzero paths cannot leave $I$, so the last equality follows
from the sign formula. We replace the entire exterior observation by
zero in the comparison. In particular, \eqref{eq:exterior} needs only
$B_r\subseteq V$ and zero constraints disjoint from $I$.

\step{An event determined by the exterior.}
Use $S_1$ and $F_1$ from Section~3 and put
\[
 E=\{F_1\cap I=\varnothing\}.
\]
Explore from $K$ through $\{m\le1\}$ in $W$ alone. The event $E$
occurs exactly when the reached set has no neighbour in $I$.
Indeed, as soon as a reached vertex has a neighbour in $I$, that
neighbour belongs to $F_1$ regardless of its height. Conversely, any
first step into $I$ requires such an edge. Thus $E$ is measurable with respect to $m|_W$.

A circuit of $m\ge2$ surrounding $I$ in $B_{2r-1}\setminus I$ implies
$E$. Any path from $K$ to its first vertex in $I$ must meet that
circuit before the last vertex. Such a path cannot have $m\le1$
at all its preceding vertices. The circuit event increases with $m$.
Comparing the moduli outside $B_{2r-1}$ with zero by
Lemma~\ref{lem:order} bounds its probability below by that in $B_{2r}$
with zero boundary data.

In this square let $A^+$ and $A^-$ be the circuit events with $h\ge2$
and $h\le-2$, respectively. Each has probability $p\ge q$ by symmetry
and \textup{(C)}. The signed heights satisfy the FKG inequality
\cite[Proposition 3.6]{H}. Indeed, the admissible fields are closed
under pointwise minimum and maximum. Sorting two values at each end of
an edge cannot increase the sum of the absolute increments. For
$t\le1$ this is the FKG lattice condition. Since $A^+$ is increasing
and $A^-$ is decreasing, their intersection has probability at most
$p^2$. Their union is exactly the modulus circuit event, as the sign
is constant along any such circuit. Hence
\begin{equation}\label{eq:abs}
 \Prob_K(E)\ge\Prob_{B_{2r}}^0(A^+\cup A^-)
 \ge 2p-p^2\ge 2q-q^2=\qa .
\end{equation}

\step{The two conditional expectations.}
On $E^c$, average \eqref{eq:exterior} over exterior moduli. This gives
\[
 \E_K[h_xh_y\ind_{E^c}]\ge\Prob_K(E^c)G^0_{B_r}(x,y).
\]
Here the signs must remain unobserved. A record that specifies signs
can give a negative conditional expectation.

On $E$, use the full record $\mathcal T$ of the level-one exploration.
The connected square $I$ misses $F_1$. By Lemma~\ref{lem:cut} the two
sites have the same offset, either $2$ or $-2$. Equation~\eqref{eq:cost2}
and the zero data on $F_1$ give
\[
 \E_K[h_xh_y\mid\mathcal T]=4+G_{F_1}(x,y)
 \ge 4+G^0_{B_r}(x,y) \qquad\text{on } E.
\]
For the inequality, apply \eqref{eq:exterior} under $\Prob_{F_1}$
and average over its exterior moduli. It suffices that $F_1\subseteq W$.
Adding the two contributions proves
\[
 G_K(x,y)\ge G^0_{B_r}(x,y)+4\Prob_K(E)
 \ge G^0_{B_r}(x,y)+4\qa .
\]

\step{Iteration.}
Apply \eqref{eq:step} first at the largest admissible radius $2^ia$
and then successively at half the preceding radius. The new boundary
distance is exactly the radius of the preceding square. The residual
covariance is nonnegative by \eqref{eq:sign}. There are
\[
 \#\{i\in\Z_{\ge0}:2^{i+1}a\le R\}
 =\max\{0,\floor{\log_2(R/a)}\}
\]
steps. If the set is empty, \eqref{eq:sign} alone suffices.
This proves \eqref{eq:pair} without any independence assumption on
the annuli.
\end{proof}

\step{One-point lower bound.}
We recover the logarithmic lower bound of \cite[Theorem 1.1(ii)]{H}
directly from \textup{(C)}. For $d=\dist_1(x,\partial D)\ge2$ set
$L=\floor{d/2}$. Every path from $x$ to the exterior first meets
$\partial D$, so $B_L(x)\subseteq D$ and $B_{L-1}(x)$ misses
$\partial D$. For zero data, fixing additional zeros on
$D\setminus B_{L-1}(x)$ can only decrease the second moment by
Lemma~\ref{lem:order}. Apply \eqref{eq:pair} to the resulting square
with both sites equal to $x$. Since $2^{i+1}r_0\le L$ is equivalent
to $2^{i+2}r_0\le d$, this gives
\begin{equation}\label{eq:general}
 \Var_D^0(h_x)\ge v_L\ge
 4\qa\max\{0,\floor{\log_2(d/(2r_0))}\}.
\end{equation}
For the remaining small distances, additional zero constraints give
$v_L\ge v_1=2t^4/(1+2t^4)>0$, so a smaller constant $c>0$ gives
$\Var_D^0(h_x)\ge c\log d$ for all $d\ge2$.
For $|\xi|\le\ell$, put $b=\floor\ell$. As in \cite[eq.~(7.4)]{H},
translate by $b$. The data $\xi+b$ lie between $0$ and $2b$.
Lemma~\ref{lem:order} bounds the second moment from below by
$\E_D^0 h_x^2$. The mean lies in $[0,2b]$ by comparison of the
signed heights with constant boundary data \cite[Proposition 3.6]{H}.
Thus $\Var_D^\xi(h_x)\ge\Var_D^0(h_x)-4\ell^2$.

\begin{corollary}[Block averages]\label{cor:block}
Under the hypotheses of Theorem~\ref{th:two}, let
$R=\dist_\infty(x,K)$ and $r_0\le L\le R/8$. Put
$\bH_L=|B_L(x)|^{-1}\sum_{u\in B_L(x)}h_u$. Then
\begin{equation}\label{eq:block}
 c\log(R/L)\le\Var_K(\bH_L)\le C\log(R/L),
 \qquad \Prob_K(|\bH_L|\ge2)\ge\qa/2
\end{equation}
for constants $c,C>0$ independent of $V,K,x,L$.
\end{corollary}
\begin{proof}
For $u,v\in B_L(x)$ we have $7R/8\le\dist_\infty(u,K)\le9R/8$
and $\max\{r_0,\norm{u-v}+2\}\le3L$. Thus \eqref{eq:pair} gives at
least $\floor{\log_2(R/L)}-2$ contributions of $4\qa$ per pair.
For $R/L\ge8$ this count is at least $\frac14\log_2(R/L)$.
Averaging over $u,v$ gives the lower bound, since the block
variance is the mean of $G_K(u,v)$ over all ordered pairs in the block.

For the upper bound use
\[
 \logp\frac{\dist_\infty(u,K)}{1+\norm{u-v}}
 \le \log\frac{9R}{8L} + \logp\frac{L}{1+\norm{u-v}}.
\]
For each fixed $u$, the average over $v$ of the last term is at most
$1/2$. Indeed, for $z\ge0$ the fraction with
$1+\norm{u-v}<Le^{-z}$ is at most $(2Le^{-z})^2/(2L+1)^2\le e^{-2z}$.
Integration gives the bound.

Finally take $y=x$ and $r=2L$ in the construction of $E$ above. Since $B_L(x)\subseteq
B_{2L-1}(x)$, on $E$ the whole block lies in one remaining component.
Given the full level-one record on $E$, Lemma~\ref{lem:shift} yields
$\bH_L=b+X$ with $b\in\{-2,2\}$ fixed and $X$ symmetric about zero.
Thus $|\bH_L|\ge2$ with conditional probability at least $1/2$.
Averaging and using \eqref{eq:abs} proves the last assertion.
\end{proof}

\newpage
\section*{\color{ink}Statement on AI use}
OpenAI Codex developed the proofs and prepared the manuscript under
human direction. It also assisted with the literature search and
performed finite checks. Separate reviews used models of the same
family. The proofs do not rely on these computations or reviews.
We use \cite[Theorem 1.1(i)]{H} as stated, without a full verification
of its proof. The manuscript has not undergone independent human review.


\begingroup\small
\begin{thebibliography}{9}
\setlength{\itemsep}{7pt}
\bibitem{denNijs}
M. den Nijs.
\emph{Corrections to scaling and self-duality in the restricted
solid-on-solid model}.
J. Phys. A \textbf{18} (1985), L549--L556.
\href{https://doi.org/10.1088/0305-4470/18/9/011}{doi:10.1088/0305-4470/18/9/011}.
\bibitem{DKMO}
H. Duminil-Copin, A. M. Karrila, I. Manolescu and M. Oulamara.
\emph{Delocalization of the height function of the six-vertex model}.
J. Eur. Math. Soc. \textbf{26} (2024), 4131--4190.
\href{https://doi.org/10.4171/JEMS/1436}{doi:10.4171/JEMS/1436}.
Section references use \href{https://arxiv.org/abs/2012.13750v2}{arXiv:2012.13750v2}.
\bibitem{FKG}
C. M. Fortuin, P. W. Kasteleyn and J. Ginibre.
\emph{Correlation inequalities on some partially ordered sets}.
Commun. Math. Phys. \textbf{22} (1971), 89--103.
\href{https://doi.org/10.1007/BF01651330}{doi:10.1007/BF01651330}.
\bibitem{H}
L. Hostetler.
\emph{Delocalisation of integer-valued Lipschitz functions on the square
lattice at the golden weight}. Preprint, 22 December 2026.
\href{https://hexagonmath.org/2612.06238v1}{Hexagon 2612.06238v1}.
\bibitem{K}
A. M. Karrila.
\emph{Logarithmic delocalization of random Lipschitz functions on honeycomb
and other lattices}. Preprint, 2023.
\href{https://arxiv.org/abs/2309.14895v1}{arXiv:2309.14895v1}.
\bibitem{OAI}
OpenAI.
\emph{Gaussian free-field limits of weighted integer Lipschitz heights}.
OpenAI Math Release, 6 October 2026.
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/Gaussian-free-field-limits-of-weighted-integer-Lipschitz-heights-October-6-2026/paper.pdf}{Preprint}
and \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/Gaussian-free-field-limits-of-weighted-integer-Lipschitz-heights-October-6-2026/build/sections/03-moments.tex\#L157-L171}{Section 3, covariance bound}.
\bibitem{Timar}
\'A. Tim\'ar.
\emph{Boundary-connectivity via graph theory}.
Proc. Amer. Math. Soc. \textbf{141} (2013), 475--480.
\href{https://doi.org/10.1090/S0002-9939-2012-11333-4}{doi:10.1090/S0002-9939-2012-11333-4}.
\href{https://arxiv.org/abs/0711.1713v2}{arXiv:0711.1713v2}.
\end{thebibliography}
\endgroup
\end{document}